\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=27mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{array,enumitem,booktabs,xcolor,tikz,fancyhdr}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[bookmarksnumbered,colorlinks]{hyperref}
\definecolor{ink}{HTML}{143556}
\definecolor{sea}{HTML}{006455}
\definecolor{rust}{HTML}{AF4625}
\newcommand{\PaperTitle}{An Improved PTAS for Maximum-Weight Independent Set of Rectangles}
\hypersetup{linkcolor=ink,citecolor=sea,urlcolor=sea,pdftitle={\PaperTitle},pdfauthor={Aniket Basu Roy}}
\setlist{leftmargin=*,topsep=4pt,itemsep=2pt}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\eps}{\varepsilon}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\subhead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\title{\vspace{-2em}\LARGE\bfseries\PaperTitle}
\author{Aniket Basu Roy\\[3pt]
\small Department of Computer Science and Information Systems\\
\small BITS Pilani, K K Birla Goa Campus}
\date{\small 26 December 2026}
\newcommand{\code}[1]{\texttt{\small #1}}
\newcommand{\wt}[1]{w(#1)}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\bb}{\max\{n,2\}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We improve the dependence on the accuracy parameter in S\'andor
Kisfaludi-Bak's deterministic PTAS for maximum-weight independent set of
axis-parallel rectangles. For $k=\lceil 1/\eps\rceil$, the exponent of $n$
decreases from $2^{O(k\log k)}$ to $2^{O(k)}$. We retain Kisfaludi-Bak's
dissection framework, weighted reduction and dynamic program.
We change how the orders on disjoint segments are constructed and transferred.
We synchronize the choices of joins across $m$ versions and stagger the
cuts of a returning path. A walk of $d$ links permitted in $r$ versions
satisfies $d+1\le 2^{m-r}$. We show how to preserve this bound when the
geometry changes at the next scale. The resulting segment dissection
has boundary complexity $2^{O(k)}$. A Lean formalization extending
Kisfaludi-Bak's development proves the approximation and binary running
time bounds for rational input, including the unit-weight case.
\end{abstract}

\section{Introduction}
An instance of maximum-weight independent set of rectangles (MISR) consists
of $n$ indexed axis-parallel rectangles $B_i$ in the plane, with rational
coordinates and nonnegative rational weights $w_i$. We maximize
$w(S)=\sum_{i\in S}w_i$ over independent sets of indices. We allow
coincident rectangles. Under the closed convention, rectangles in $S$
must be disjoint, even at their boundaries, and input rectangles may be
segments or points. Under the interior convention, both side lengths
must be positive and only interior intersections are forbidden.
Unit weights give the cardinality problem. Write $\OPT$ for the optimum.

\subhead{Starting point and contribution.}
Kisfaludi-Bak~\cite[Theorem~1.1]{KB} gave a deterministic PTAS for
weighted MISR with running time $n^{2^{O(k\log k)}}$, where
$k=\lceil1/\eps\rceil$. Our work builds directly on his PTAS and its
Lean development~\cite{KBLean,KBSource}. We use his combs, panels,
geometric sweeps, method of combining scales, weighted reduction and
dynamic program. The improvement comes from modifying the strip orders
in his Lemma~4.2 and reducing the scale ratio. We also adapt the
computation of the boundary budget in his binary algorithm.

\begin{theorem}[Improved accuracy dependence]\label{target}
There are absolute positive integers $C,d$ and one deterministic program
on four binary stacks with the following property. For every real
$0<\eps<1$, use the rational header $\delta=1/k$ with
$k=\lceil 1/\eps\rceil$. On any valid instance with either disjointness
convention, the program returns an independent set $S$ satisfying
\[
 w(S)\ge(1-\eps)\OPT
 \qquad\text{in at most}\qquad
 \max\{n,2\}^{\,2^{Ck}}(N+2)^d
\]
primitive steps. Here $N$ is the binary size measure for the instance defined in
Section~\ref{algorithm}. For rational $\eps$ one can instead supply
$\eps$ itself, counting the header in the input length.
\end{theorem}

The bound includes $n=0,1$. For $n\ge2$ this gives
$n^{2^{O(1/\eps)}}$ times a polynomial in the bit length.
The algorithm requires neither a dissection nor an optimal solution as input.

\subsection{A brief history of MISR}
Agarwal, van Kreveld and Suri~\cite{AKS} studied rectangle selection
for map labeling. They gave a logarithmic approximation for arbitrary
rectangles and a PTAS for equal-height rectangles in the cardinality
problem. In advance reservations on a line network, the two axes can
represent the route and the occupied time interval, as in Lewin-Eytan,
Naor and Orda~\cite{LNO}. Lingas and Wahlen~\cite{LW} obtained a
subexponential exact algorithm in their work on box graphs.

\subhead{Approximation ratios.}
Chalermsook and Chuzhoy~\cite{CC} achieved a randomized
$O(\log\log n)$ approximation for unweighted MISR. Chalermsook~\cite{Ch}
related this bound to coloring and the integrality gap of the clique
relaxation. For weighted rectangles, Chan and Har-Peled~\cite{CH}
obtained an $O(\log n/\log\log n)$ approximation. Chalermsook and
Walczak~\cite{CW} used an $O(\omega\log\omega)$ coloring bound, where
$\omega$ is the clique number, to achieve $O(\log\log n)$ for weights.
Mitchell~\cite{Mit} gave the first polynomial-time constant-factor
approximation for unweighted MISR. G\'alvez et al.\ obtained a factor
of $3$ in their SODA paper~\cite{GKS} and $2+\eps$ in the journal
version~\cite{GK}. Gajjala et al.~\cite{GKRR} obtained $2+\eps$ for
weighted MISR.

\subhead{Approximation schemes.}
Adamaszek and Wiese~\cite{AW} gave a quasi-polynomial-time approximation
scheme for weighted MISR using dynamic programming over polygons.
Chuzhoy and Ene~\cite{CE} reduced the running time for the unweighted
problem to $n^{\mathrm{poly}((\log\log n)/\eps)}$.
Kisfaludi-Bak~\cite{KB} achieved polynomial time for fixed $\eps$ by
bounding the complexity of each dissection step independently of the
number of rectangles and of the depth of the tree. Our improvement
concerns the dependence of this local bound on $\eps$.

\subsection{Why synchronize the orders?}
A long chain of constraints can force an intricate cut through a
dissection. A constraint created at one scale can survive at every
later scale. Dropping a small fraction of the inherited constraints
at each scale can therefore cost too much. At the scale where a constraint first appears,
we decide which versions may lose it and track this choice across
all later scales.

\subhead{Where the logarithm goes.}
Kisfaludi-Bak~\cite[Lemma~4.2]{KB} maintains
$m=\Theta(k)$ versions of one physical matching. At each end of a
new link he omits the link in a version with a longest incident path.
His induction counts the versions that witness a walk. Paying a factor
polynomial in $m$ for each lost witness gives the bound $m^{O(m)}$.

We retain the longest-path rule and synchronize the resolution of
pending links across all versions. We choose the omissions when a link
is resolved. For a walk crossing a single new join, we find one
additional old witness for each of its two parts. The witnesses can
differ, and the resulting factor is two. On a cyclic strip we change
which repeated traversals are permitted. We number the boundaries once
for all versions and stagger the cuts among the maximizing versions.
A permitted walk crossing $h$ successive new returns misses at least
$h$ of these witnesses. This pays for all $h+1$ old parts and yields
$|W|+1\le 2^{m-r}$ for a walk $W$ permitted in $r$ versions.

\subhead{The other source of growth.}
Kisfaludi-Bak also counts whole strips through $O(\log m)$ rounds
of contraction~\cite[Lemma~4.2]{KB}. In our synchronized construction
we decide the remaining joins by comparing priorities at each pair.
One overlay suffices even when the competitors vary along an interval.
We count lists during the rounds and assemble the geometric path
tiling afterwards. The factor $m^{O(\log m)}$ is absorbed by $2^{O(m)}$.
Section~\ref{cyclic} proves that the new permissions suffice through
this assembly and every subsequent transfer. Section~\ref{costs}
shows how to apply the original geometric sweep to a single selected
version at the smaller scale ratio. These constructions are existential.
The algorithm never enumerates the elementary intervals of a return.

\subsection{Dissections and the two geometric bounds}
A frame is a closed rectangle containing the objects strictly in its
interior. A dissection is a finite rooted tree of regions with the frame
at its root. At each internal node the children have disjoint
interiors and their union is the parent.
Each step costs the total number of sides of the parent and all children.
A leaf costs its own number of sides. Complexity means the maximum cost.
An isolated family has an injection into the leaves with each object
strictly inside its assigned leaf.

In the segment problem a region may be a finite union of closed
positive-area grid rectangles. Boolean operations select open
two-dimensional cells on a common finite grid and take the closure.
At a diagonal contact count both corner
incidences. In the rectangle problem the regions are disks, that is,
closed simple orthogonal polygons including their interiors.

We first improve the segment bound in Kisfaludi-Bak's construction.
For the scale bounds, fix an integer $j\ge3$ and write
\begin{equation}\label{parameters}
 m=1024j,\qquad s=m^2,\qquad a=2^m,\qquad
 L=2^{1057\cdot8712\,j}.
\end{equation}
\begin{theorem}[Segment dissection]\label{segment}
Let $V$ be a finite family of pairwise disjoint, positive-length closed
axis-parallel segments strictly inside a proper rectangular frame.
Parallel segments have distinct supporting lines. A dissection of
complexity at most $L^{17}$ isolates at least
$(1-1/(64j))|V|$ of the segments.
\end{theorem}
In particular, for any $0<\eta\le1$ take
$j=\max\{3,\lceil1/(64\eta)\rceil\}$. The width is at most
$2^{156\,545\,928j}=2^{O(1/\eta)}$. For the weighted reduction we
instead take $j=k+2$. Section~\ref{costs} proves Theorem~\ref{segment}.
Sections~\ref{weighted} and~\ref{algorithm} derive Theorem~\ref{target}.

\section{A sharp bound for joining two paths}\label{sec:words}

We start with an abstract problem that isolates the choice made at
each end. There are $m\ge1$ versions. A word on
$\{0,\ldots,m-1\}^2$ records one ordered pair per edge of a path.
The pair lists the two versions omitting that edge, with equality
allowed. A version sees a word if it is absent from both entries of
every letter. Reversal reverses only the order of the letters.

A deterministic rule $F$ maps each word to a version. To join $x$ to
$y$, insert the letter $(F(x^{\rm rev}), F(y))$ between them.
Both ends therefore use the same rule, reading away from the join.
Start from the empty word. Allow contiguous factors, reversals, and
joins of any two words already generated, with reuse.

\begin{theorem}[Symmetric end choices]\label{selector}
One rule works simultaneously for every $1\le r\le m$. Every word
$w$ visible in $r$ versions satisfies $|w|+1\le2^{m-r}$.
Conversely, for every rule and every such $r$, there is a generated word
visible in at least $r$ versions with $|w|+1=2^{m-r}$.
\end{theorem}
\begin{proof}
Choose a version seeing a longest prefix of the argument of $F$.
Maintain the bound for all contiguous factors. It holds for the empty
word, and restriction and reversal preserve it. A factor crossing a new
join has the form $u e v$ with $u$ a suffix of $x$ and $v$ a prefix
of $y$. If $r$ versions see it then the first entry of $e$ names
another version seeing $u$ and the second names another seeing $v$.
Thus $r<m$ and
$|u e v|+1=(|u|+1)+(|v|+1)\le2\cdot 2^{m-r-1}$.

For the converse take $w_0$ empty and join $w_j^{\rm rev}$ to $w_j$.
Both entries of the inserted letter are $F(w_j)$. At most one more
version disappears and the vertex count doubles. Induction gives
$|w_j|+1=2^j$ with at least $m-j$ witnesses. Set $j=m-r$.
\end{proof}

The lower bound uses a common deterministic rule and unrestricted
reuse. It does not bound adaptive geometric dissections. A geometric
join also has to preserve the order across a continuum of positions
and handle a path returning to itself. We address these issues next.

\section{The geometry inherited from Kisfaludi-Bak}\label{sec:panels}
We state the panel result we use, including the quantitative bounds
from the formalization. In what follows, KB refers to
Kisfaludi-Bak~\cite{KB}, and the names of upstream Lean results refer
to the source revision in~\cite{KBSource} of the development~\cite{KBLean}.

\subhead{Combs and scales.}
Endpoint coordinates of different segments may be tied. First extend
each segment a little along its line, inside pairwise disjoint open
neighborhoods in the frame. Choose the two new endpoint coordinates
successively outside the finitely many forbidden values, including the
perpendicular supports. Parallel supporting lines are already distinct.
This gives general position without loss, since isolating an extension
isolates its original segment in the same leaf.

Use KB's thresholds, powers of $L$ decreasing down to $L$. At threshold
$e$, insert transverse spines that cross at least $e$ free segments,
avoiding earlier combs, until no eligible spine remains. A spine and
the segments newly assigned to it make a comb. Each such segment has
two arms meeting at its base on the spine. It is never assigned again.
All versions use the same combs, even if a version discards a segment.
Begin with the empty comb system at the last stopped threshold before
the first insertion. If there are no insertions, begin and end at $L$.
At an advance from $d=Le$ to $e$ write $b$ for the cumulative number of
spines and $v$ for the number of new assignments.

\subhead{Panels and physical vertices.}
A panel is a region of the tiling together with an ordered interval
of levels. A vertex is a panel at a level. It has two labeled copies
corresponding to its ports, padded with unused copies if necessary.
A port reads the position along a spine as a strictly monotone
piecewise linear function into the level interval. We call this
function its \emph{clock}. A supported arm starts in the relative
interior of a port, lies otherwise in the panel interior and is read
at one level. In a corner panel one may picture the sweep as
$\max\{f(x),g(y)\}$, with $f,g$ the two increasing clocks in local
coordinates. The free-segment bounds concern the resulting straight
pieces of a cut. Only the hull of the active bases on a port needs to
be matched.

\begin{lemma}[Kisfaludi-Bak's panel construction]\label{lem:panels}
Let $p_0$ count panels and unsupported arms together before an advance.
There is a common refinement for all versions with $p_1$ such objects,
$\tau$ transfer intervals and $\lambda$ new link intervals, where
\[
 p_1+\tau+\lambda\le476p_0+28624b .
\]
At most $64b$ arms are unsupported. The transfers are monotone interval
bijections forming a partial injection on copies. They send each base
copy supported before and after the advance to its new occurrence.
The preimages of two arriving copies at one vertex belong to one old
vertex. New links match the doubly supported bases of new assignments
and use no arriving copy.
\end{lemma}
\begin{proof}
We invoke KB Lemma~4.1 and its quantitative refinement in
\cite{KBSource} (\code{geometric\_transfer} and
\code{supported\_transfer}). The provisional tiling has at most $40b$
panels and at most $64b$ missed arms. Refining it creates at most
$f=34(2p_0+3\cdot40b)$ panels while keeping the missed-arm bound.
Each contributes at most two transfers and the fresh pairings use
at most $4f$ intervals in total. Thus $7f+64b$ suffices.

Two features of that refinement are important here. When two adjacent
ports receive old arms from different panels, the inward rectangular
sweeps can be restricted to their respective old sweeps. The two
resulting rectangles have disjoint interiors, even if their closures
touch. Each retains the continuing arms from its own port. The
remaining area is subdivided without cutting these rectangles. When
the ports share an old panel, the old clocks themselves can be reused,
allowing unused times. Thus equality of two new readings implies
equality of the old readings even at auxiliary levels between bases.
An old vertex may split. Two distinct old vertices cannot merge.
The quantitative form of the same result bounds a refined panel
by 32 sides and at most two exceptional protrusions. On a straight
boundary segment it bounds the number of contacts with free input
segments by $18(e+2)$. Each interior sweep cut can be covered by at
most two straight segments with at most $12(e+2)$ such contacts in
total. These are the estimates used in Section~\ref{costs}.
\end{proof}

\section{Synchronized contraction}\label{model}
Sections~\ref{model} and~\ref{cyclic} modify the construction of
KB Lemma~4.2. The common matching and the use of several versions
are inherited from that lemma.
We first work within one scale. We then explain how to put the results
of the rounds into KB's geometric order, transfer that order to the next
scale, and bound the cost over all scales.

\subhead{The interval model.}
A physical link matches two copies by position on a spine. Each link
map is a strictly monotone bijection between intervals and admits a
piecewise linear extension. An actual pair represents a segment base.
We also keep auxiliary pairs between bases. Intervals can be singletons
and may include or exclude either endpoint. All partitions are disjoint
with these endpoint conventions. In particular the image of every
interval under a link map is an interval.
We use $m$ versions on the same panels. Across the versions all links belong to one partial matching of copies. This includes any auxiliary pairs we use between actual bases. At a vertex, a walk arriving at one copy continues only from the other. Thus walks starting at a specified copy agree until one stops. We count links with multiplicity. We refer to a panel together
with a choice of copy as a \emph{track}.

A path strip consists of a list of rows, each a panel subinterval, with full link bijections between successive rows using opposite copies at each internal row. This identifies the rows with a common parameter interval. For every parameter the list is a path. A one-row path has two distinct end copies. A strip has just two end intervals, regardless of its number of rows. A cyclic strip adds a partial return $\rho$ between opposite ends and stores the phase data described below. Rows partition the panel levels in each version. The return is increasing by the port sign argument of \cite[p.~14]{KB}. Orient each panel boundary counterclockwise and give a port sign $+1$ if its level increases with this orientation, $-1$ otherwise. The sign of a link is minus the product of its two port signs. When a circuit crosses a panel, its two port signs are opposite. The product around a circuit is positive.

\subhead{Two orders on a cyclic strip.}
We distinguish the phase intervals that determine which walks a version
permits from the coarser blocks of length $s$ used for geometric sweeps.
We call the former the \emph{native phases} because they are determined
when a return is installed. The latter will be constructed in
Section~\ref{cyclic}. They need not have the same boundaries.

\subsection{Walk permissions}\label{transfer}
In KB's availability test~\cite[Lemma~4.2, proof of (2)]{KB}, a cyclic
strip with $u$ rows permits walks of at most $m^2u$ steps, including
returns across blocks and in ordinary blocks. We keep this length test
for the geometric sweep in Section~\ref{costs}. For the induction on
the number of witnesses we use the following permissions instead.
Every subwalk of a path strip is permitted, in either direction. A cyclic
strip stores its primitive list and the partial return relation between
its ends. We permit a traversal of the primitive rows using at most one
return, in either direction, whenever the required physical links are
present. This includes a return across a phase boundary. A walk using
several returns must lie on a single path obtained by opening a native
phase, as defined in Section~\ref{self}. Two permitted single returns
cannot in general be concatenated. Fixed actual returns require equal
ranks only at their own coordinates. We use the terms \emph{available} and \emph{offered} for walks permitted in this sense. The empty walk is always permitted.
These rules are closed under reversal and taking contiguous factors.
We call every edge of the represented path or cyclic relation a
\emph{formal edge}, whether or not it represents a retained segment.
An edge can be traversable without being required for the geometric order.

For every physical walk $W$ available in $r\ge1$ versions we maintain
\begin{equation}\label{inv}
                          |W|+1\le 2^{m-r}.
\end{equation}
For a positive-length walk record only the ordered pairs of copies used by
its directed steps. Consecutive pairs switch to the opposite copy at
the common level. Unused copies at the two extreme vertices do not
belong to the record. Every primitive list can be followed once without a return. Hence \eqref{inv} bounds its row count by $2^{m-1}<a$. It holds at initialization even for $r=m$.

At initialization the frame is one panel with one row per version.
We show that a round preserves \eqref{inv} whenever it holds at the
start of the round. Section~\ref{cyclic} proves the same for changes
of scale. The distinction between permission and retention will be
essential there. Only retained actual segments must be protected by
the geometric order, while the bound \eqref{inv} applies to every
permitted walk.

\subsection{Synchronized rounds and the common neighbor relation}\label{round}
Only the fresh link maps on new spines begin as pending maps. Pending status is common to \emph{all} versions. The two copies of each pending pair are free ends of path strips everywhere. We resolve a pair in one round globally, even if some versions omit it. Once resolved it cannot be pending again. Neither end of a pending pair belongs to a cyclic strip. This holds initially since the new links use spine copies with no incoming transfer, and new cyclic strips below use only end intervals reserved for resolved pairs.

Overlay all path end intervals on both sides of the pending maps. Call each resulting interval of pairs an \emph{atom}. Label its two terminals $A$ and $B$. Throughout an atom, each terminal in each version belongs to a fixed path strip and a fixed end slot, and the length of that path is constant. A slot includes the copy label, even on a one-row strip.

\begin{lemma}[Common neighbor]\label{common}
From any pending terminal $a$, at most one other pending terminal is reachable as the opposite end of its current path, over all versions together.
\end{lemma}
\begin{proof}
Start at $a$ and leave its vertex by the other copy when possible. All versions follow prefixes of one physical walk by the common matching. When a prefix reaches another pending terminal, that terminal is free in every version. No prefix can pass it. This includes length zero when the other copy is already pending.
\end{proof}

\subsection{When an atom can meet itself}\label{self}
Two pending pairs conflict if, in some version, a terminal of one
and a terminal of the other occupy the two \emph{opposite} end slots
of the same path at the same parameter. A pair conflicts with itself only when
its two distinct terminals occupy these slots. This includes a
one-row path. We first process every atom for which a conflict occurs internally. By the fixed end slots, such a path cannot connect two $A$ terminals or two $B$ terminals. In a witnessing version the two slots are opposite ends of the same strip $S$. Use its primitive parameter and orient the pending map from $A$ to $B$. It becomes an increasing bijection
\[
                              \rho:I\longrightarrow J
\]
between subintervals of that parameter. A genuine internal conflict gives $I\cap J\ne\varnothing$. At parameter $x$ in this intersection the old path runs from $A(x)$ to $B(x)$, whereas the pending pair runs from $A(x)$ to $B(\rho(x))$.

\subhead{Which versions realize the return?}
Let $d$ be the length of $S$. At a witness $x_0\in I\cap J$, no version has a longer path from $A(x_0)$ since $B(x_0)$ is pending. Every version of length $d$ must reach that very terminal. Reversing the argument gives exactly the same set of maximizers at $B(x_0)$. Lengths at each slot are constant on the entire atom. Thus a single set $P$ of $p\ge1$ versions maximizes length at both slots throughout. In each of these versions the path from $A(x)$ for $x\in I$ agrees link for link with the witness path, and likewise from $B(y)$ for $y\in J$. In each maximizing version the path from $A(x_0)$ reaches $B(x_0)$.
The fixed end slots thus belong to one list in that version throughout
the atom. Identify its parameter with the witness parameter using the
$A$ slot on $I$ and the $B$ slot on $J$. These identifications agree on
the overlap because both trace the same complete physical path there.
They are monotone in the same direction, since the same ordered
sequence of full link bijections connects the slots. Thus $\rho$
is the same physical relation in all $p$ versions.

In each other version both paths are strict prefixes from their respective ends. A strict prefix cannot reach a pending terminal since the witnessing path continues through the copy there. In particular on $I\cap J$ these shorter paths cannot connect any two pending terminals. This argument also works when $d=0$, in which case $p=m$.

\subhead{Common blocks.}
We adapt KB's return construction~\cite[Section~4.2]{KB}.
We use common moving blocks of at most $m$ elementary intervals
and then add version-dependent cuts inside them. Extend $\rho$ to an increasing piecewise linear homeomorphism of the line. Mark the endpoints of $I,J$ and both coordinates of every actual pending pair in the atom. In each component of nonfixed points meeting the marks, write $f=\rho$ or $\rho^{-1}$ so that $f(x)>x$ there. Begin at the leftmost mark $z$ and form
\[
                [z,f(z)),\ [f(z),f^2(z)),\ \ldots
\]
until strictly past the rightmost mark in that component. This terminates because a finite limit at or before the rightmost mark would be fixed inside the component. These elementary intervals are consecutive. Every moving actual pair joins two successive ones, in one direction or the other.

Cut the list at boundaries in a uniformly chosen residue class modulo $m$. Charge crossing actual pairs as lost in every version. The probability for each moving actual pair is $1/m$. The complementary gaps are ordinary blocks, containing only fixed actual returns. Split these gaps at any endpoints of $I,J$ there and isolate such endpoints as singletons. Form the whole blocks on the extended coordinate before intersecting
with the parameter range. Only the fringe restrictions below are
clipped. In particular a moving block used in the interior consists
of complete elementary intervals.

\subhead{Interior and fringes.}
Let $U$ be the union of the whole common blocks contained in $I\cap J$. It is one interval, possibly empty, since a block between two
contained blocks also lies in the overlap. A surviving actual pair
touching $U$ has both coordinates in one block of $U$. For a
moving pair this follows from consecutiveness and survival of the
common cut. For a fixed pair the coordinates coincide. Delete all pending pairs with exactly one coordinate in $U$, including auxiliary pairs. Every actual pair so deleted was already charged at a common cut. At $x\in U$ both ends of the realizing path are reserved by this atom, including any ends whose partners were just discarded. An end of a strict prefix in another version cannot reach any other pending terminal. Consequently processing all such interiors cannot interfere with any remaining pair or with another interior.

Outside $U$ only $O(m)$ pieces are needed per atom. Indeed, between corresponding left endpoints of $I$ and $J$ there is just one iterate step, and likewise on the right. A nontrivial step lies within one moving component, with endpoints marked, so it meets only a bounded number of elementary intervals. A difference of endpoint inclusion at a fixed coordinate requires at most a singleton. The overlap outside $U$ meets at most two incomplete blocks, each with at most $m$ elementary intervals. Split these fringes at elementary boundaries and interval ends. An actual fixed return is in $U$, since fixed endpoints are isolated in ordinary gaps. Restrict the remaining pairs to the source and target pieces, discarding restrictions with no actual pairs and those across the common cuts. The map is monotone, so there are only $O(m)$ restrictions. Each retained restriction has source and target in distinct elementary intervals. In particular its source and target parameter sets are disjoint, including auxiliary coordinates. It now has no internal conflict in any version by the maximizer and strict-prefix arguments. The same conclusion holds for the atoms that never had an internal conflict.

\subhead{Staggered cuts on the interior.}
Resolve all pairs with both coordinates in $U$ now. Choose one version $j_0\in P$, for example its least index. Omit every return there and keep the primitive path on $U$. In the other versions of $P$ retain a single cyclic strip on $U$, with the original return restricted to both coordinates in $U$. Keep all common block boundaries.

Assign distinct residues modulo $p$ to all $p$ versions of $P$, including $j_0$. Within each common moving block, number the internal elementary boundaries consecutively in the physical order of the witness. Use this same numbering in every version, even when its local
parameter runs in reverse. More precisely, index the elementary
intervals of each common moving block by $0,\ldots,h-1$ in the
chosen witness coordinate. The boundary between $E_{a-1}$ and
$E_a$ has label $a$. For a return between these cells count the
boundary even if the parameter at one end equals the boundary point.
Transport the cells as sets. A decreasing coordinate change $g$
takes $[u,v)$ to $(g(v),g(u)]$. In version $j\in P\setminus\{j_0\}$ cut also at the boundaries of its residue, and exclude all actual pairs across these cuts in that version. Call the resulting pieces phase blocks. Each has at most $p$ elementary intervals.
To open such a phase, use a common coordinate $x$ in its first cell.
Read the primitive list at $x,f(x),f^2(x),\ldots$ in succession,
orienting it so that the last copy at $f^i(x)$ joins the first
at $f^{i+1}(x)$. When $f$ is the inverse return this reverses the
primitive traversal. The permitted walks with several returns are
the contiguous factors of these paths and their reversals.
A given moving actual pair suffers at most one extra exclusion. We charge that exclusion once, by the reservation in Section~\ref{cyclic}. Ordinary blocks require no additional cuts. The whole list of blocks shares one primitive strip.

For versions outside $P$, join the shorter paths by the entire restriction to $U\cap\rho^{-1}(U)$ in the domain of $\rho$. The two paths are distinct and no path participates twice, since neither strict prefix reaches another pending terminal. This is one interval of joins per such version. It may restore an already charged pair as an auxiliary link. We never rely on that pair to recover a discarded segment. All auxiliary links still belong to the original matching. If $p=1$, the one maximizing version simply omits every return.

\subhead{Why compact storage is possible.}
Only the endpoints of $U$ and of the restricted domain and image require interval splits for these joins. Crossings between internal blocks of $U$ are accounted for through the cyclic order or the exclusion list. They require no additional rows.

\subsection{Selecting the other joins and proving the invariant}\label{invariant}
KB contracts the remaining links separately in each version by a
random choice of one end per strip~\cite[Lemma~4.2]{KB}. We use
one priority order across all versions. After resolving the interiors,
use the remaining restrictions as atoms. They have no internal conflicts. Give these atoms a uniformly random strict priority order. Select a pair if its atom beats the atoms of all pairs conflicting with it. This test is \emph{pointwise}. Different pairs of one atom can face different competitors. By Lemma~\ref{common}, each pair faces at most two competing atoms, so its selection probability is at least $1/3$. In every version each current path touches at most one selected pair, and each selected pair joins two distinct paths.

Apply KB's longest-path omission rule at the time of selection.
At each terminal of a selected pair, choose a version maximizing the
length of the path starting there, breaking ties by index. Omit the join in the chosen versions, at most two, and perform it everywhere else. Remove the pair globally from the pending family. The terminals of unselected pairs remain free, although their paths may have grown. The priority test is realizable by a bounded interval refinement, counted in Section~\ref{account}.

\begin{lemma}[Simultaneous walk bound]\label{walking}
If \eqref{inv} holds before a round, it holds after that round.
\end{lemma}
\begin{proof}
Consider a physical walk $W$ available in $r$ versions after the round. Let $A_i,B_i$ denote the
old and new offers of version $i$. Let $M$ be the union of old
traversable links with the opposite-copy switch. Set $F$ true on
both directions of every pair pending at round start and traversable
afterwards in at least one version. This includes auxiliary returns
across cuts. A walk with no flagged step lies on an unchanged old
strip or in one old path fragment, so it was already available.

For a pending copy $t$, let $L_i(t)$ be the complete outward old
path of version $i$, starting by switching copies. Every old offer
following $M$ from $t$ is a prefix of $L_i(t)$. Indeed its first
source, if present, is opposite $t$ in the unique row owning this
level. That row is at a free end of a path, and continuing in that
version is deterministic. Thus maximizing over these paths maximizes
over \emph{all} old offers from $t$. A selected residual join is
absent in each designated omitting version. For an interior return
$j_0$ omits every occurrence, including auxiliary ones. These are the
two endpoint omission requirements.

\emph{One new step.}
Write $W=W_1 e W_2$ with one newly installed step $e$. The factors $W_1$ and $W_2$ are old offers in every witness by factor closure and the
zero-hit case. Reading $W_1$ backwards with its steps reversed and
$W_2$ forwards gives walks following $M$ from the two incident copies,
since the switches were unchanged. At the terminal adjacent to each part a version omitting $e$ had a path at least as long as that part. It traces the identical old part by the common matching, reading backwards at the first end if necessary. For an interior return take $j_0$ at both ends. It has no cyclic allowance at all for that return. Thus each nonempty old part has an additional witnessing version, possibly different for the two parts. A zero-length part obeys the same numerical bound since $r<m$. By induction,
\[
       |W|+1=(|W_1|+1)+(|W_2|+1)
                 \le 2\cdot 2^{m-r-1}=2^{m-r}.
\]

\emph{At least two new steps.}
Let their number be $h\ge2$. In one witnessing version such a walk can only have arisen from a cyclic closure on one $U$. Indeed, ordinary joins and joins of shorter paths are disjoint on the pre-round paths. The first directed flagged pair identifies its unique initial atom,
including at a singleton or endpoint. In every version witnessing
the same word, its multiple hits must therefore be in the cyclic
closure of this atom. The interior and residual operations are
disjoint on the old parameter paths, as detailed in Section~\ref{install}.

Let $u$ be the directed factor between the first and second hits.
It is one complete old primitive path of $d$ links. Every zero-hit
factor of $W$ lies within an initial, intermediate or final fragment
of such a path and has length at most $d$. Factor closure and the
zero-hit case give $A_i(u)$ for every $i$ with $B_i(W)$.

To identify \emph{all} old witnesses, let $t$ be the target copy of
the first hit. The traversal $u$ follows the old matching from $t$
and its final switch reaches the source of the next hit, free in all
versions. Any incident path of length at least $d$ therefore agrees
with $u$ and cannot continue. A version offering $u$ has an incident
path at least that long by the prefix property. Hence the old
witnesses of $u$ are exactly the maximizers $P$ of this atom. If
$d=0$, the two pending slots are opposite at one vertex, every
incident path is empty and $P$ consists of all versions.

For one witnessing traversal write $c_0,\ldots,c_h$ for the elementary
indices before and after the successive hits. The walk is a subpath
of one opened phase block. The relation $f([z_a,z_{a+1}))=
[z_{a+1},z_{a+2})$ for $z_{a+1}=f(z_a)$ holds including at left
endpoints. Thus the indices change by unit steps with no reversal.
The physical pairs, the common atom coordinate and exact cell ownership
give the same boundary labels in every witness. In particular the
set of labels is precisely
\[
 [\ell,\ell+h)\cap\mathbb Z,\qquad \ell=1+\min(c_0,c_h),
\]
also for backwards walks. Enumerate $P$ by assigned residues. If
version $P[k]$ offers $W$, every used boundary is internal to a
single phase of that version and avoids residue $k$ modulo $p$.
The wholly omitting version cannot offer $W$. Thus we have one tuple $(u,P,\ell)$ for all witnesses. There are at most $p$ cells
in a phase, so the $h$ labels have distinct residues.
It follows that $r\le p-h$. The intervening path was available in all $p$ versions before this round, so
\[
 |W|+1\le (h+1)(d+1)\le (h+1)2^{m-p}
        \le 2^{m-p+h}\le 2^{m-r}.
\]
This closes the induction for \eqref{inv}. This use of distinct residues requires the common physical numbering.
\end{proof}
\begin{center}
\begin{tikzpicture}[x=1.82cm,y=1cm,font=\small]
\foreach \i in {0,1,...,5}{
\fill[ink!6] (\i+.02,0) rectangle (\i+.98,.54);
\node[ink] at (\i+.5,.27) {$E_{\i}$};}
\foreach \i in {1,2,3,4,5}{
\draw[ink,thick] (\i,-.04)--(\i,.58);}
\foreach \i/\j in {1/1,2/2,3/3,4/4,5/0}{
\node[ink] at (\i,.84) {$\j$};}
\node[anchor=east,ink,font=\footnotesize] at (-.05,.84) {Residue};
\draw[->,very thick,sea] (2.5,-.23)--(5.5,-.23);
\foreach \i in {3,4,5}{\fill[sea] (\i,-.23) circle (2pt);}
\end{tikzpicture}\par
\small\emph{Example.} For $m\ge6$ and $p=5$, let version $0$ omit the return. A walk from $E_2$ to $E_5$ crosses boundaries with residues $3,4,0$. Only versions $1$ and $2$ can witness all three traversals.
\end{center}

\subsection{Interval counts and installation}\label{account}
Count $S$ whole lists over all versions, including cyclic lists, and
$P$ pending interval maps counted once globally. Here $P$ is a count, distinct from the maximizing set of Section~\ref{self}. Write $H=S+P+\Pi$, where $\Pi$ denotes the fixed padding for the panel and matching data, specified in Section~\ref{sizechange}.
These counts omit internal phase boundaries and the pieces of a
piecewise linear map. We prove that one round gives $H'\le512m^2 H$.
\subhead{An order fact.}
Two families of $u$ and $v$ nonempty intervals on a line, each family pairwise disjoint, have at most $u+v-1$ intersecting pairs if $u,v>0$. Indeed the ordered list of nonempty intersections has nondecreasing indices in both families and at each transition at least one index increases. This also handles singletons and missing endpoints. Summing on tracks gives the safe bound $u+v$. Likewise, the common refinement of interval partitions of one interval into $b_1,\ldots,b_s$ cells has at most $1+\sum_i(b_i-1)$ cells, by the same index argument. Pullbacks by decreasing maps merely reverse orders.

\subhead{Initial atoms.}
In version $j$ with $S_j$ strips there are at most $2S_j$ path end slots. Their overlay with the $2P$ terminal intervals has at most $2P+2S_j$ nonempty intersections. Each terminal interval is covered, so the excess over one part per terminal is at most $2S_j$. Pull both terminal partitions back to the parameter of each pending map. Refining across all versions gives at most
\begin{equation}\label{atoms}
                         A\le P+2\sum_j S_j=P+2S\le2H
\end{equation}
initial atoms. This uses actual cell endpoint types and the convention that $S$ already sums over versions. Each terminal now has fixed strip, slot and length in each version.

\subhead{An atom with an internal conflict.}
Remove pairs with a coordinate in $U$. Each remaining actual pair
that survives the common cut lies in a moving block. Indeed a fixed
pair lies in a whole ordinary block. Its moving block meets both $I$
and $J$, hence also $I\cap J$ by the interval Helly property.
It is incomplete, since otherwise it would belong to $U$.
At most two incomplete blocks meet the overlap, one at each end.
A pair in one of them crosses an internal boundary between two
successive elementary intervals. For each boundary the source interval
is clipped to $I$ and to the inverse image of the target interval in
$J$. These restrictions have disjoint sources. They already separate
the source and target of every retained restriction, even on auxiliary
points. There are at most $2(m-1)$ possible boundaries.

For completeness, all range endpoint comparisons can be made constant
at an additional cost of six intervals \emph{in total per initial atom}.
Let $\alpha,\beta$ bound $I$, let $\gamma,\delta$ bound $J$, and set
$y=\rho(x)$. Write $[u:t]$ for $0,1,2$ according as $u<t$, $u=t$ or
$u>t$. The six scores in
\[
 ([x:\alpha]+[y:\alpha]+[x:\gamma])
 +([x:\beta]+[y:\beta]+[x:\delta])
\]
are nondecreasing in $x$. The first parenthesis is at least three,
as is seen by comparing $\alpha$ and $\gamma$ and using
$x\ge\alpha$, $y\ge\gamma$. The second is at most three by the
reverse argument. The total lies in $[3,9]$. A constant total fixes
all six comparisons. The remaining comparisons of $y$ with
$\gamma,\delta$ agree with those of $x$ with $\alpha,\beta$ by the
increasing bijection. Refinement by the sum therefore introduces at most
six additional parts, including any singleton contacts. Discard parts
without a surviving actual pair. An atom without internal conflict
needs only one part. Thus the number $K$ of residual atoms satisfies
\begin{equation}\label{fringe}
 K\le(2m+4)A .
\end{equation}

\subsubsection{Detecting all neighbors with one map per terminal}
The $K$ residual atoms have no internal conflicts. Throughout this section, use the path strips from the start of the round. Only residual terminals are marked as possible competitors. Section~\ref{install} proves that installing the interiors does not affect any of these paths.

\begin{lemma}[Disjoint opposite-end images]\label{max}
For each of the $2K$ residual terminal intervals $E$, choose one version maximizing the incident path length, breaking ties by index. Let $F_E$ take a terminal in $E$ to the other free end of this path. Then
\begin{enumerate}
\item $F_E$ is a strictly monotone bijection onto a single interval of one track.
\item For $x\in E$ a residual terminal $y$ is the other end in some version if and only if $F_E(x)=y$.
\item All $2K$ image intervals $F_E(E)$ are pairwise disjoint on their respective tracks, even at points outside the residual terminal set.
\end{enumerate}
\end{lemma}
\begin{proof}
The maximizing version is constant on $E$ by \eqref{atoms}, since every restriction stays within an initial atom. Its two slot maps give the first assertion by composition with an inverse.

Start from $x$ and leave by its opposite copy. All versions follow prefixes of the same physical path, by the common matching. If a prefix ends at a pending terminal $y$, no longer path can continue through that copy, which is free in every version. A maximizing version therefore ends at $y$. The converse follows from the definition of $F_E$.

For the third assertion, suppose the selected paths from $x$ and $x'$ have the same opposite end $z$, possibly in different versions. Read both backwards from $z$. In both witnessing versions $z$ is free, and the backward walks agree until one stops. At that point the shorter walk has reached $x$ or $x'$, a globally free terminal. The other walk cannot pass it. Hence $x=x'$. The source intervals were disjoint. This also proves the claim for zero-length paths, since the two end slots of such a path are distinct.
\end{proof}

\subhead{A single overlay gives all decisions.}
For each terminal interval $E$, let $d_E$ be the number of residual terminal intervals meeting $F_E(E)$. The two families in this overlay are disjoint within themselves, by Lemma~\ref{max}. Thus $\sum_E d_E\le4K$. Each intersection pulls back to one interval in $E$. The complementary gaps encode absence of a competitor. This gives at most $2d_E+1$ cells on $E$. Pull the two end partitions back to each residual atom and refine. The total number $C$ of decision intervals is at most
\begin{equation}\label{decisions}
                         C\le K+2\sum_E d_E\le 9K .
\end{equation}
Each interval knows the two competing atom labels or their absence. The two length maximizers for omission were fixed already. No table of decisions in the neighboring intervals is needed.

\subsubsection{Installation without recursive alignment}\label{install}
\subhead{Why the old paths suffice.}
For a returning atom, choose an overlap witness of length $d$. A path reaching the other pending terminal in that witness cannot be extended in any version. Reversal and the fixed slots show that the same versions maximize at both ends throughout the atom, as in Section~\ref{self}. On $U$ both slots in a maximizing version are reserved by this atom, including positions whose partners were discarded. In every shorter version a strict prefix cannot end at another pending terminal, since the longer witness continues through that copy.

Consequently an interior cannot consume any path containing a residual terminal or a terminal of a different interior. In a maximizing version reserve the single interval $U$ as a cyclic strip or as a path in the wholly omitting version. In a shorter version the source of the interior join is $I\cap U\cap\rho^{-1}(U)$, one interval. Join the corresponding two disjoint families of shorter paths using the full restriction, retaining already charged crossings as auxiliary links when necessary. Phase cuts inside $U$ change required pairs and admissible walks, without breaking the primitive strip into separate lists.

\subhead{Why pullback stops.}
Give the $K$ atoms fixed distinct priorities. A pair wins exactly when its atom beats each competing label. Even a competitor that loses to a third atom still counts. The label of a competitor is unchanged when it is subdivided into decision intervals. Consequently no boundary between two such intervals supplies a new label for any neighbor. This proves that \eqref{decisions} is sufficient for the entire priority calculation.

In a given version, two winning pairs cannot use one parameter path. That would require opposite strict priority inequalities or an internal conflict. A winning pair also cannot have both terminals on the same parameter path. Omissions only remove joins. For a fixed decision interval that is joined, the two old parameter intervals are therefore disjoint whenever they belong to the same list. Restrict to them and concatenate by the pending bijection. Leave every complementary interval as a separate old list.

\subhead{Counting the output.}
In one version there are at most $A+C$ operations, each consuming at most two old parameter intervals and producing at most one new list. Removing $t$ disjoint intervals from one old parameter interval leaves at most $t+1$ nonempty intervals. Summing this bound, including strips set aside earlier, gives
\[
         S'\le S+3m(A+C),\qquad P'\le C .
\]
Here the surviving pending maps are the losing decision intervals. Each remains a map in physical copy coordinates. It may cross boundaries of newly created path strips. All of its terminals are still free. At the next round the initial overlay \eqref{atoms} handles exactly these crossings. If desired, that overlay can be computed immediately as the first operation of the next round. It cuts pending maps and does not require another cut of the strips.

With the fixed padding included in both counts, \eqref{atoms}--\eqref{decisions}
give $A\le2H$, $K\le8mH$ and $C\le72mH$. Consequently
\begin{equation}\label{roundcount}
 H'\le(1+72m+222m^2)H\le512m^2H .
\end{equation}
In particular, throughout the rounds we pay for whole lists. We postpone
the assembly of their geometric representations until the rounds end.

\section{Cyclic strips at the next scale}\label{cyclic}
Two uses of a return require care. A cut through the plane must preserve
the pairs at the bases of retained segments. A walk at a later scale
must also be short, even when it uses auxiliary pairs exposed by a
restriction. We describe how to meet both requirements.

\subsection{Physical coordinates and the two partitions}
At the creation of a cyclic list, let $g(u)$ be the level on its
first row at primitive parameter $u$. Use $x=g(u)$ as the coordinate
and denote its range by $D$. This change of coordinate is invertible
even on a decreasing chart or a singleton. We keep this coordinate
throughout the life of the list. At a later panel transfer we restrict
its domain and transport the row charts.

\subhead{The exact return relation.}
Write $t_0(v)$ for the free copy at the first row and $t_1(u)$ for
the free copy at the last row before closure. For each retained $u$,
follow $t_1(u)$ to its partner $z(u)$ under the \emph{full} pending map,
even if the partner is outside the retained restriction. This uses
$\rho$ in the witness coordinate when the last slot is $A$ and
$\rho^{-1}$ when it is $B$.
The atom fixes the slots, so $z(u)$ lies on the track of $t_0(v)$.
Following the primitive rows and then the full pairing gives a
fixed itinerary. The port-sign argument of Section~\ref{model} gives
an increasing piecewise linear map from $g(u)$ to the level of $z(u)$.
Extend it to an increasing homeomorphism $h$ of the line by translations
at the two limiting endpoints, using a single translation for a singleton.

For all retained $u,v$ we have
\[
 \operatorname{turn}(u,v)
 \ \Longleftrightarrow\ z(u)=t_0(v)
 \ \Longleftrightarrow\ g(v)=h(g(u)).
\]
Indeed, the installation restricts the full pairing at both ends.
On the common track, equality of levels determines equality of copies.
The equivalence includes auxiliary pairs. A partner outside the
restriction determines the clock reading only. It contributes no edge.
Thus the exact departure domain is $D\cap h^{-1}(D)$ and the arrival
domain is $D\cap h(D)$. The declarations
\code{primitive\_ends} and \code{before\_of\_full} formalize this step.

\subhead{The phase data.}
At installation of a moving return let $\mathcal P$ be the ordered
maximizing family, $p=|\mathcal P|$, and $\lambda$ its physical boundary
index from Section~\ref{self}. Record the two physical end copies
(the \emph{pins}), the original elementary cell and the starting
coordinate in the original orbit that determines the traversal.
Reserve, for this actual pair, the version
\begin{equation}\label{reserve}
                 \mathcal P[\lambda\bmod p],
\end{equation}
with zero-based indexing. A return from one cell to the next is
\emph{authorized} in a version of $\mathcal P$ retaining the cycle
when both coordinates lie in a single native phase of that version.
An ordinary adjacency in the primitive path is always allowed.
A stationary return lies on a fixed fiber. It needs no moving phase.
By construction, excluding the wholly omitting version and the
version in \eqref{reserve} suffices for a moving pair internal to a
common block. These two versions may coincide.

\subhead{The geometric blocks.}
For the sweep use KB's orbit numbering~\cite{KBSource}. On each moving
component choose an origin and write $z_i=h^i(z_0)$, $i\in\mathbb Z$.
A point belongs to cell $i$ on $[z_i,z_{i+1})$ for rightward motion and
on $(z_{i+1},z_i]$ for leftward motion. The iterates exhaust the
component in the two directions, since a finite limit is fixed.
Thus the cell index satisfies $n(hx)=n(x)+1$. For a shift
$\theta\in\{0,\ldots,s-1\}$ put points of one component together when
\[
                 \left\lfloor (n(x)-\theta)/s\right\rfloor
\]
is the same. Every fixed point forms a singleton block. There may
be infinitely many such geometric blocks. We store the return and
its numbering and count only the finite subdivisions used below.
A formal edge is \emph{protected} for this order when it is a
path edge or it belongs to the cyclic relation restricted to one
geometric block. For an actual moving return we require both this
protection and native authorization. A moving pair crosses a
geometric boundary for exactly one shift.
Choose a shift separately for each new cyclic list, minimizing the
number of its eligible actual pairs cut in that version. Once chosen,
a block and its shift are inherited. We call such a cut a \emph{trim}
to distinguish its cost from the common and native cuts of Section~\ref{self}.

\subsection{Why restriction requires a subdivision}
A restriction need not be a union of whole geometric blocks. For example,
take $D=[0,2)$ and prescribe $h(x)=x+1$ for $0\le x<1$. Every
increasing extension satisfies $h(0)=1$ and $h(1)\ge2$. No point
of $D$ maps to $0$. Thus $0$ would have to be the first point of its
orbit within a complete block contained in $D$. For $s\ge3$ the block
would also have to contain $h^2(0)$, which lies outside $D$.
This rules out simply declaring the entire clipped interval regular.

Keep the union of all whole geometric blocks contained in $D$ as the
\emph{center}. It is one interval, possibly empty. At most two other
blocks meet $D$, at its ends. Each such clip lies in a moving block.
The following argument also applies to an entire moving block exposed
by a later transfer.

\begin{lemma}[Subdivision in the original phases]\label{subdivide}
A clip of a moving geometric block can be partitioned into at most
$s$ intervals. Keeping all ordinary adjacencies there and the formal
returns whose two parameters lie in one piece preserves every
authorized return within the clip. Every walk on the retained edges
lifts to a permitted walk of the original list.
\end{lemma}
\begin{proof}
Read the clipped interval in orbit order, reversing the order for
leftward motion. The geometric rank runs monotonically from among
$0,\ldots,s-1$ and increases by one at each forward return.
Intersect the disjoint native phase intervals with the clip, using
the original endpoint ownership. Treat each uncovered point as its
own singleton. For one resulting interval with minimum and maximum
ranks $i,j$, give it label
\[
                  \begin{cases}
                   i+1& j\ge i+2,\\
                   i& j\le i+1.
                  \end{cases}
\]
The labels are nondecreasing, since the maximum rank of one interval
is at most the minimum rank of any later one. Each nonempty label
therefore gives one interval. An authorized return lies within one
native phase and hence within one label.

If $j\ge i+2$, earlier intervals have labels at most $i$, and later
ones have labels at least $j$. Thus label $i+1$ consists of that
native phase alone, restricted to the clip. In such a phase the row
charts identify the physical links with consecutive links of the opened
phase path. In particular, inverse iteration to its original starting
cell gives the same starting coordinate for successive returns.
This lifts every subpath in either direction. Every other label uses
at most two adjacent ranks. A walk along the primitive rows has a
fixed traversal direction, so two returns would use three successive
ranks. At most one return is possible, and the single-return permission
covers it even if it is a newly exposed formal edge. Empty labels are
discarded. There are at most $s$ labels.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.46cm,y=.80cm,font=\small]
\foreach \i in {0,...,7}{
\fill[ink!6] (\i+.02,1.22) rectangle (\i+.98,1.85);
\node at (\i+.50,1.535) {$\i$};}
\node[anchor=east] at (-.1,1.55) {Rank};
\foreach \l/\r/\t in {0/1/0,1/2/1,2/5/3,5/6/5,6/8/6}{
\fill[sea!13] (\l+.02,.16) rectangle (\r-.02,.91);
\draw[sea,thick] (\l+.02,.16) rectangle (\r-.02,.91);
\node[sea] at ({(\l+\r)/2},.54) {$\t$};}
\node[anchor=east] at (-.1,.56) {Label};
\draw[ink,thick] (0,1.08)--(8,1.08);
\end{tikzpicture}
\caption{An aligned example of the subdivision rule for eight ranks.
The phase meeting ranks $2,3,4$ is isolated by label $3$.
The last piece can use only one return. The proof also allows phase
endpoints strictly inside rank intervals.}
\label{fig:clip}
\end{figure}

\subsection{Assembling the center and both ends}\label{sewing}
Keep each nonempty center as a cyclic list, even if no actual return
survives there. Use Lemma~\ref{subdivide} on each clipped end.
On an end piece $J$, the departure domain of a return is
$J\cap h^{-1}(J)$ and its arrival domain is $J\cap h(J)$.
These are intervals with exactly their inherited endpoints. Transport
these restrictions to the last and first rows, respectively. The
other adjacencies use all of $J$.

\subhead{One owner for every vertex.}
Within a version the original row tiling identifies a unique list,
row and base parameter at every vertex. At a vertex shared by
consecutive end edges this recovers the same parameter for the common
row, hence the same clipped piece. Center vertices and vertices of
different lists cannot intervene. By induction a nonempty walk on
end edges stays in one piece. It lifts by Lemma~\ref{subdivide}.
Walks on ordinary paths lift by inclusion. Every nonempty center
stores the original permission predicate restricted to it.

We use the path tiling of Kisfaludi-Bak's formalization
(\code{end\_overlay}, \code{forward\_windows} and
\code{strips\_from\_windows} in~\cite{KBSource}). A departure band is
an interval on one copy on which the next edge has a fixed target
track and a monotone chart. We apply the tiling after separating the
centers and subdividing the clipped ends. We give the count because
successive cuts made independently on each row could cost too much.

\subhead{Quantitative tiling bound.}
For one version let $p_0$ count the input lists, $r_0$ their rows,
and $f\le p_0$ the nonempty centers. There are at most $r_0$ panels,
by ownership of their lowest levels. There are at most
$z=2r_0+4sap_0$ departure bands, since each cyclic list gives at most
$2s$ end pieces and each piece uses at most $2a$ bands. Overlay the
departure bands and at most $2fa$ bands for the two copies of all
center rows, testing membership at both copies of each vertex.
The end overlay of~\cite{KBSource} separates singleton contacts and
records whether either direction stops. Removing the center cells
leaves a partition $\mathcal G_0$ of the remaining copies with
\[
                 |\mathcal G_0|\le24(z+2fa)+6r_0 .
\]

Extend the matching on the remaining copies to an involution $M$
by fixing unmatched copies. Write $\iota$ for the switch to the
opposite copy. Then $F=\iota\circ M$ permutes the remaining copies
and is a monotone interval bijection on each cell of $\mathcal G_0$.
At a stop, this convention reverses the direction for the refinement
only. It adds no edge. To form $\mathcal G_{i+1}$, overlay
$\{F(I):I\in\mathcal G_0\}$ with $\mathcal G_i$ and pull the nonempty
intersections back by $F$. The first family is disjoint by bijectivity.
The order fact of Section~\ref{account} gives
\[
 |\mathcal G_{i+1}|\le|\mathcal G_0|+|\mathcal G_i|,
 \qquad |\mathcal G_a|\le(a+1)|\mathcal G_0|.
\]
A cell of $\mathcal G_a$ determines the track labels, stop tests
and charts for the first $a+1$ positions. By lifting and~\eqref{inv}
this covers every complete path. A circuit would admit arbitrarily
long walks, so every nontrivial component has two ends.

Start at an end and read only to the first stop. If the successive
outgoing copies are $x_0,\ldots,x_n$, including the unused copy at the
stop, the reverse reading is $\iota x_n,\ldots,\iota x_0$.
Fix a total order on the tracks and keep the lexicographically smaller
sequence of track labels. For even $n$, equality would identify the
opposite central copies, also when $n=0$. For odd $n$, it would put
both ends of the central link on the same track, contrary to the
spine pairing. Thus we choose each path exactly once, including an
isolated vertex as a one-row path. Each chosen starting cell yields
one list by successive application of its charts. Restoring the $f$
centers gives the bound (\code{Sewing.tight})
\begin{equation}\label{sewcount}
                 (a+1)\bigl(24(z+2fa)+6r_0\bigr)+f .
\end{equation}
If $S$ counts all input lists across versions, $\sum r_0\le aS$,
$s\le a^2$, and $a\ge 2^{1024}$. Summing~\eqref{sewcount} gives at
most $a^{13}S$ lists. We pay this factor once after all rounds at
the scale.

\subsection{Changing panels}\label{panelchange}
Let $T$ be the common partial injection on copies of
Lemma~\ref{lem:panels}. Transport a link only when both of its used
copies have images. For an interior switch, both copies of the vertex
must arrive at the same new vertex. The converse at an arriving switch
is automatic. Its preimages belong to one old vertex and are distinct
by injectivity, so they are opposite copies.

\subhead{The event partition.}
We use the interval tests and division into whole blocks of
Kisfaludi-Bak's formalization~\cite{KBSource}. Our refinement
(\code{classifiedDivision}) retains the reason why each slice opens.
Overlay the intervals of definition of $T$ on both copies of each
old panel. In the destination overlay their image intervals and pull
back the corresponding tests. On each resulting test interval we
know which copies transfer, their destination tracks and charts,
and whether both copies arrive at the same vertex. The last test uses
the no-merger property of Lemma~\ref{lem:panels}.

For a given cycle, pull each test interval meeting a row back to the
persistent parameter by that row's chart. Call each such incidence a
\emph{row hit}. The family $\mathcal F$ of nonempty pullbacks has at
most as many members as row hits. A geometric block $B$ is split by
a test $J$ if $B\cap J\ne\varnothing$ and $B\setminus J\ne\varnothing$.
A test can split at most two blocks, since each block strictly between
two that meet $J$ is contained in $J$. Hence the family $\mathcal E$
of split blocks has size at most $2|\mathcal F|$. A fixed singleton
cannot be split. This test uses the given ownership of every endpoint.

Choose one representative per whole geometric block. For each
$J\in\mathcal F\cup\mathcal E$, assign a representative the code
$0,1,2$ according as it is before, in, or after $J$. Give all
points of its block the sum of these codes. The representatives are
ordered with the blocks, so every summand is nondecreasing. Equal sums
force equality of every code. The nonempty level sets are therefore
intervals of whole blocks, numbering at most
\[
       1+2|\mathcal F\cup\mathcal E|\le 1+6|\mathcal F|.
\]
Each split block is isolated by its own code. Every other slice
has constant test membership, since each of its blocks agrees with
its representative on every test. In
particular, each row there lies in one test interval. This proves
the slice count used below and explains why an event at a shared
endpoint does not require changing its owner.

\subhead{Which slices can be retained?}
A transported row must have one destination track and a single
monotone interval chart on its domain. Pointwise agreement of the
two arriving copies alone does not imply this condition. For example,
both copies could travel together on each side of a test boundary
and change destination panels at the boundary. Use the following
cases in order.
\begin{enumerate}
\item \emph{Intact slice.} Retain a slice precisely when the transported
cyclic strip is regular and both copies of every row are carried
together at every parameter (\code{CycleDivision.saved}). Regularity
requires valid row charts with fixed tracks, unique row ownership,
and a domain consisting of whole blocks with the inherited numbering.
On a slice with constant tests, carriage of both copies suffices.
Each transported row then uses one transfer chart composed with
its old chart. Injectivity preserves unique ownership, and restriction
to whole blocks preserves the numbering. This is
\code{transport\_clock} of~\cite{KBSource}. Retain the original
parameter, $h$, numbering, shift and permissions on the surviving
domain.
\item \emph{One exposed moving block.} If an unsaved slice is a single
moving block, apply Lemma~\ref{subdivide} before transferring its
retained links. At a common intermediate row the inverse images
of the two copies determine one old vertex and hence one base
parameter. A surviving walk thus stays in one piece and lifts by
that lemma, even if it uses a newly exposed formal link.
\item \emph{Uniform break.} Every remaining unsaved slice has constant
tests. Some row must fail to carry both copies together, since otherwise
the first case applies. The same row fails at every parameter.
Open the slice, keeping the transferred edges. As in KB's broken-strip
argument~\cite[Lemma~4.2]{KB}, two successive returns would require
the complete intervening primitive traversal, including its two end
switches. All rows would then carry both copies together at the
intermediate parameter. This is impossible, even for a primitive
of zero links. The single-return permission suffices.
\end{enumerate}
A fixed singleton needs no additional cut. For ordinary paths and
opened slices, split on the transported departure and arrival
intervals and fill vacant positions by the path tiling of
Section~\ref{sewing}. This gives unique ownership also at singleton
levels. A path may lose one end copy without losing the other.

\begin{lemma}[Preservation of physical data and lifting]\label{lift}
Under any sequence of transfers and intervening rounds, an intact
restriction retains the original phase test, with its original orbit
seed and its physical boundary indices. Opening preserves every
authorized pair protected by its geometric block whose used copies
transfer. Every nonempty permitted walk immediately after transfer
has the same old lift in all witnessing versions.
\end{lemma}
\begin{proof}
For a surviving cyclic list keep its chart at creation and the
composition $T_*$ of the partial injections since then. A surviving
pin $x$ is represented by $T_*x$. The \emph{full} permission test
on a walk $w$ requires the current formal edges and switches and
the original permission on the unique inverse word $T_*^{-1}w$.
For geometric protection we additionally require each edge to lie
within a geometric block. We need the full test for opening.
At creation this description holds by construction. An intact
transfer replaces $T_*$ by $T\circ T_*$. The inverse first recovers
the preceding walk and then the original one. A transported row
may reverse its readings, but the original parameter is unchanged.

Recover a surviving pin in the witness coordinate of its original
common moving block. If its original position $x$ belongs to
$E_i=[z_i,z_{i+1})$, its unique seed in $E_0$ is $f^{-i}(x)$.
This calculation takes place in the original grid, even if the seed
no longer belongs to the restriction. In particular the included
endpoint $z_i$ has seed $z_0$. The excluded right endpoint of the
block belongs to no cell of that block. Images of cells retain their
endpoint sets under decreasing charts. A return between $E_i$ and
$E_{i'}$ has label $\max\{i,i'\}$ in either direction. Neither the
geometric numbering nor a later clipping changes the tuple
$(\mathcal P,\lambda,\lambda\bmod|\mathcal P|)$.
A rebuild copies each surviving old cyclic list and its table, since
new joins operate on the free ends of paths. Induction proves the
first assertion. When a list is opened, the two opening cases above
retain every required edge inside its block, and future uses of a
retained edge on a path are ordinary path uses.

Finally, take the entrywise inverse under $T$ of the used copies
of any nonempty new walk. At each intermediate switch these form
opposite copies of one old vertex. The case analysis provides a
permitted old walk in each witnessing version. Injectivity forces
all these walks to agree, independently of any unused end copies.
This proves simultaneous lifting. The empty walk needs no lift.
\end{proof}

It follows from Lemmas~\ref{walking} and~\ref{lift}, and the same
inclusion of offers in Section~\ref{sewing}, that \eqref{inv} holds
throughout the construction. The bound is on walks permitted by the
phase tables. In particular, opening and then admitting \emph{all}
walks on a path is legitimate only after proving the lifting assertion.

\subsection{Size at an advance}\label{sizechange}
Let $Q$ count the panels, unsupported arms and common directed interval
maps, plus $3m$ times the number of panels and the total number of
rendered rows over all versions. The sum of the terms other than rendered rows is the padding $\Pi$. The extra panel term will pay for
idle rows in Section~\ref{costs}. Initially $Q=1+4m$.
Write $X=Q+b$. For clarity we give the generous bounds used in the
formal proof. The transfer precedes the new rounds.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Quantity in one version & Upper bound\\
\midrule
Slices after transfer tests & $a^2 X$\\
Pieces after subdivision & $a^3 X$\\
Departure bands for the path construction & $a^5 X$\\
Length bound used by the tiling & $sa\le a^2$\\
Total rows after transfer & $a^{15} X$\\
\bottomrule
\end{tabular}
\end{center}
Here are details of the size estimate. Write $p$ and $p'$ for the old
and new panel counts, $u$ for the old count including unsupported arms,
$A_0$ for the number of old common directed intervals and $A_1$ for the
new one. Put $D_0=476u+28624b$. Restricting the old maps by the transfer
intervals on their two sides gives $A_1\le A_0+2D_0$ by the order
fact of Section~\ref{account}. With $z\le2Q$ bounding the initial
departure bands and number of cycles, the number of slices is at most
\[
                   6(za+12D_0+3p)+z .
\]
Indeed, the row overlay counts one initial piece per row and the
additional endpoint tests on the disjoint tracks. Each transfer
boundary contributes a bounded number of tests on the two copies,
including singleton contacts. This is the hit count used by
\code{classifiedDivision}. For $d_1$ slices use
the allowance $D_1=sd_1$, including intact slices and unused slots.
Each piece contributes at most two departure directions per row,
including the restricted return. Overlaying with the old path domains
and the transfer tests gives the band bound in the table.
In detail, the band bound is
$w_0=2D_0+24(z+2aD_1+2A_0)+6p+D_1$,
by applying the interval chart count to the $z+2aD_1$ departure bands.
For a band bound $w_0$ and length cap $l=sa$ the tiling calculation
in \code{splitPrice\_le} gives at most
\[
 (l+1)^2\bigl(24(w_0+2w_0l+2A_1)+12p'\bigr)+w_0l
\]
rows, including cyclic rows. Substitution proves the stated row
bound. These estimates use $s\le a$ and $a\ge2^{1024}$.

Including all versions, the new pending maps and fixed padding, the
initial count $H$ for the rounds is at most $a^{17}X$.
Take $t=2(\lfloor\log_2 m\rfloor+1)$ rounds, allowing empty rounds.
Since $m\ge3072$, $(512m^2)^t\le2^m=a$.
For example, for $u=\lfloor\log_2m\rfloor\ge11$,
$2(u+1)(11+2u)\le2^u$ by induction.
Combining \eqref{roundcount}, \eqref{sewcount} and the row bound gives
\begin{equation}\label{growth}
 Q'\le a^{17}a\,a^{13}a(Q+b)\le c(Q+b),
 \qquad Z=msa,\qquad c=Z^{32}.
\end{equation}
Fixed padding can be carried unchanged through these multiplications.

\subsection{Loss across all scales}\label{losses}
Counts of losses in this subsection are summed over versions until
we explicitly average. Each pending identifier is one actual input
segment. A rejected identifier in a version remains rejected there.
We may keep its link for the analysis as a formal edge.

\subhead{One round.}
Partition the $N$ pending identifiers into the $C_0$ lost at a common
cut, the $I_0$ resolved in interiors, the $R_0$ selected outside and
the $N'$ still pending. Choose the common cuts by averaging, so
$mC_0\le N$. Given these cuts, the probability bound of
Section~\ref{invariant} gives an order with
$R_0\ge(R_0+N')/3$, or $N'\le2R_0$. Each new
interior identifier can meet at most one new cyclic list per version
by unique ownership. Averaging the geometric shift separately on
each list therefore trims at most $mI_0/s=I_0/m$ occurrences in all.
There are at most two ordinary omissions per resolution. Apart from
the reserve in \eqref{reserve} the charge $q$ satisfies
\[
 q\le mC_0+2(I_0+R_0)+I_0\le5(N-N'),\qquad N'\le 2N/3 .
\]
Here the last inequality for $q$ follows by substituting
$N=C_0+I_0+R_0+N'$ and $N'\le2R_0$.

\subhead{All rounds at one threshold.}
Since $(2/3)^2<1/2$, the remaining count after $t$ rounds satisfies
$mN_t\le N_0$. Summation and discarding that remainder costs at most
$6N_0$. The additional reservation \eqref{reserve} is made at most
once per new assignment, since the physical pair has a unique
resolution and its label is preserved by Lemma~\ref{lift}. This
accounts for every native cut, including one exposed at a subsequent
transfer. With $v$ assignments, $N_0\le v$. Loss of support costs
at most $64mb$ by Lemma~\ref{lem:panels}. On this contraction
branch the total loss $x$ satisfies $x\le7v+64mb$. Since
$e\ge L\ge128m$, we obtain
\begin{equation}\label{lossstep}
                            2x\le14v+eb .
\end{equation}
There is also a direct branch. If discarding all newly assigned or
newly unsupported segments already satisfies~\eqref{lossstep},
transfer the old layer directly. Only~\eqref{lossstep} is used for
the sum across thresholds.

\subhead{Summing the spine charges.}
Let $b_-$ be the previous spine count. The new spines assign at least
$e(b-b_-)$ segments. Thus for the free counts $F,F'$,
\[
 2(eb+F')\le 2F+Le b_- .
\]
Adding over consecutive thresholds, with the first spine count zero,
bounds $\sigma=\sum eb$ by $2n$. Each input is assigned at most once,
so twice the total loss is at most $14n+\sigma\le16n$. Choose one
version whose loss is at most $8n/m=n/(128j)$. Let $T$ be the family
retained by this version at the end. At every earlier scale each
member of $T$ was free or had its two supported arms linked by a
protected pair. We will use this same family at every scale.

\section{From the synchronized orders to the segment bound}\label{costs}
We now give the scale calculation in the form used by the Lean proof.
We use the geometric sweep and dissection results of
Kisfaludi-Bak~\cite[Sections~4.3--4.4]{KB} in the quantitative form
of~\cite{KBLean}. The estimates below specify which inputs to
these results change. In this section $K$ denotes a side bound,
independent of the earlier count of residual atoms.

\subsection{Using a single selected version in the geometric sweep}
Write
\[
 g=c^{32}=Z^{1024},\quad K=(gZ)^4,\quad B=20s^3.
\]
Since $m=1024j\le2^{11j}$, the scale choice in \eqref{parameters}
satisfies
\begin{equation}\label{room}
 Z=m^3\,2^m\le2^{1057j},\qquad
 c^{16}K^2=Z^{512+8\cdot1025}=Z^{8712}\le L .
\end{equation}
In particular $L\ge\max\{8K^2,10^{100}\}$ and $c\ge256j$.
Using $B^m$ in the sweep would lose the improvement. We need the
geometric sweep only for the version already selected in
Section~\ref{losses}.

The upstream sweep tests the lengths it certifies at each position.
For a path, these are bounded by \eqref{inv}. For a cyclic list the
geometric test allows up to $s$ copies of the primitive list, irrespective
of the stricter native phase test. The primitive list has at most $a$
rows. Thus every length for the selected layer is at most $sa$.
Within a moving geometric block, a point in cell $i$ is ordered
by its inverse iterate into the first cell of the block. Hence the
two coordinates of a return internal to the block receive equal ranks.
Fixed fibers have their own level. This protects the assigned base
pairs of the selected version.

\begin{lemma}[Number of slots for one sweep]\label{slots}
For one application of the geometric sweep, the selected layer can
be placed in a system of $h\le3m$ slots with
\[
 h\ge4,\quad sa<B^{h-1},\quad 48384B^h\le c,\quad
                  (ghsB^h)^3\le K .
\]
\end{lemma}
\begin{proof}
Let $p$ be the least integer with $B^p>Z$, and set $h=p+4$.
Since $Z=m^3 2^m$ and $m\ge3072$, $B^{2m}>Z$ and $h\le3m$.
By minimality and $B\le Z^4$,
$B^h\le ZB^5\le Z^{21}$. Thus $48384B^h\le Z^{32}$, and
$hs\le3ms\le Z$ gives
$(ghsB^h)^3\le Z^{3(1024+1+21)}\le (gZ)^4$.
The strict length inequality follows from the choice of $p$.

Place the selected layer in slot zero. In every other slot put
a single unlinked row per panel. A positive certified length has
only the active slot as witness and is less than $B^{h-1}$.
Zero lengths meet the bound in every slot. These are the witness
tests required by the upstream sweep. The extra rows are covered
by the $3m$ panel term in $Q$. These auxiliary slots are used only
for the local sweep. The averaging in Section~\ref{losses} has
already been done over the original $m$ versions.
\end{proof}

\subsection{The geometric estimates used in the proof}
A packing at threshold $d$ covers the frame by groups with connected,
pairwise disjoint interiors and places each of its retained segments
inside one group interior. Each group admits a nested family of swept
prefix regions. Both the group and each prefix have at most $K$ sides.
Outside a countable set of exceptional coordinates, every point of the
group interior lies on some prefix frontier. For any one prefix all
but at most $Kd$ retained segments lie in its interior or are disjoint
from it. These conditions are inherited by every subfamily.

\subhead{The induction invariant.}
We use the quantitative form of KB's grouping and cutting
arguments~\cite{KB,KBSource}. The grouping uses planar separators
on the tile adjacency graph~\cite{LT,KB}. Put $G=L^2$. At a given
threshold write $V\subseteq T$ for the still surviving family and
$\mathcal Q$ for its packing, with $|\mathcal Q|\le2Q$. Alongside
the packing maintain the invariant \code{CurrentGroups} of
\cite{KBSource}. There is a partial dissection of complexity at
most $10^{100}G^8$ whose leaves contain all segments of $V$, each
in a leaf interior. There are two finite sets of points.
The set $M$ contains an interior mark for each current group.
The set $R$ consists of at most $A$ remembered points in the frame
interior. Each leaf has at most $512G^2$ sides, at most $2G$ reflex
vertices, and at most $G$ points of $M$ in its interior. Every
reflex vertex of a leaf in the interior of the frame belongs to $R$.
The invariant and the packing conditions persist on passing to a
subfamily of $V$, keeping the tree, groups and both point sets.

\begin{enumerate}
\item \emph{Initialization.}
At the initial stopped threshold $d$, any vertical line meets at most
$d+2$ horizontal input segments by the stopping condition
(\code{stopped\_depth}). Sweeping the frame by vertical cuts away
from the exceptional coordinates therefore gives a one-group packing,
since $d+2\le Kd$ (\code{frame\_sweep}, \code{Global.frame}).
Start with $V=T$, one leaf equal to the frame, a single interior
mark and $A=0$, as in \code{group\_start} of~\cite{KBSource}.

\item \emph{Local sweep.}
At an advance from $d=Le$ to $e$, use the selected layer of padded
size $Q'$ in~\eqref{growth}. Lemma~\ref{slots} and the contact bounds
of Lemma~\ref{lem:panels} allow us to apply KB's \code{stopped\_charge}
to this layer. We obtain a packing $\mathcal Q'$ of a subset
$T'\subseteq T$ into at most $2Q'$ groups at threshold $e$, with
\[
           \ell=|T\setminus T'|,\qquad c^8\ell\le 2ceQ'.
\]
This application needs no contraction on the auxiliary slots.
Restrict both packings to $V\cap T'$. The loss from $V$ is at most
$\ell$, and the partial tree still satisfies the invariant.

\item \emph{Advancing the tree.}
Apply \code{advance\_groups} of~\cite{KBSource} to the two restricted
packings. Its size condition $8K^2\le G$ follows from~\eqref{room}.
The result is a tree satisfying the same invariant for the next
packing and a subfamily of $V\cap T'$. For $u$ sweep cuts and the
updated memory bound $A'$ we have
\[
 L^2u\le A+2Q',\qquad A'\le A+8K^2(2Q+u).
\]
At most $Kdu$ further segments are lost. To see the roles of the
point sets, first move the old leaves and points by a frame-preserving
coordinate change so that $R$ avoids the exceptional sweep coordinates
(\code{group\_shift}). The segments remain in their leaves and the
marks still witness the current groups. Take one generic interior
sample per next group, forming $M'$. The sweep cuts use $R\cup M'$,
of size at most $A+2Q'$, giving the first inequality. The old marks
$M$ control the refinement of the current leaves along the current
groups. They are replaced by $M'$ in the next invariant. There are
at most $2Q+u$ slabs, each with at most $8K^2$ sides. Adding their
reflex points to the memory once per slab, even when it meets
several leaves, gives the second inequality.

\item \emph{Terminal step.}
At $d=L$ the invariant and $8K^2\le L$ allow the lossless completion
\code{group\_close} of~\cite{KBSource}. The entire dissection has
complexity at most $10^{100}(L^2)^8\le L^{17}$.
\end{enumerate}
This application of the upstream lemmas uses the same comparison
family $T$ at all scales and a decreasing sequence of surviving
subfamilies $V$. It is formalized in \code{glue\_scales}.

\subsection{Summing the geometric losses}
\begin{proof}[Proof of Theorem~\ref{segment}]
Set $\gamma=16K^2$. Let $y$ be the additional geometric loss still
to be incurred from a partial tree at threshold $d$, and let $z$
be the sum of $eb$ over its remaining advances. We apply KB's credit estimate
(\code{fast\_credit} and \code{fast\_credit\_initial}
in~\cite{KBSource}) with the new scale parameters.
\begin{equation}\label{credit}
                  c^8\gamma y\le d(\gamma cQ+A)+\gamma c^4 z .
\end{equation}
At the terminal step $y=0$. Write $y',z'$ for the subsequent values,
so $y\le y'+\ell+Kdu$ and $z=eb+z'$. Since $c^8K\le L$ and
$8K^2\le L^2$, the two inequalities for $u$ and $A'$ imply
\[
 c^8\gamma Kdu\le e\gamma(A+2Q'),\qquad
 A'\le 2A+\gamma Q+2Q' .
\]
Substitution in the induction hypothesis gives
\[
 c^8\gamma y
 \le e\bigl((\gamma+2)A+\gamma Q+4\gamma cQ'\bigr)+\gamma c^4z'.
\]
With $Q'\le c(Q+b)$, the inequalities $\gamma+2\le L$,
$1+4c^2\le Lc$ and $4c^2\le c^4$ give \eqref{credit}.

At the root we can remove the first term on the right of
\eqref{credit}. If there is an advance then $b\ge1$, so
$Q\le c\le cb$ and $Q'\le c(c+1)b$. Use $A=0$ and
$c+4c^2(c+1)\le c^4$ directly in the preceding display to obtain
$c^8\gamma y\le\gamma c^4z$. If there is no advance, $y=0$.
Thus $y\le2n/c^4\le n/(128j)$ by the spine sum.
Together with the loss $n/(128j)$ in the selected version, we lose
at most $n/(64j)$. The terminal estimate gives the required width.
The endpoint extensions in Section~\ref{sec:panels} preserve isolation.
\end{proof}

\section{Kisfaludi-Bak's weighted reduction at the new width}\label{weighted}
We now instantiate the reduction in KB Section~3 and its formal
version~\cite{KBLean}. We include the calculation to show how the new
segment bound propagates. Put
\[
 j=k+2,\quad \rho=\frac{1}{64j},\quad
 P=L^{17},\qquad W=L^{130}.
\]
\begin{lemma}[Weighted dissection on the rank grid]\label{grid}
Fix any rectangular frame containing the proper ranked boxes strictly
in its interior. For any independent index set $U$ and nonnegative
rational weights, there is a disk dissection of that frame at budget
$W$ isolating a subset
of $U$ of weight at least $(1-1/j)w(U)$.
\end{lemma}
\begin{proof}
\subhead{Ranking preserves the objective.}
On each axis, sort endpoints by coordinate, endpoint type and index.
At a tie, place ends before starts when touching is allowed, and starts
before ends for closed rectangles. Replace each coordinate occurrence by
its rank. A strict gap on the rank grid is equivalent to the required
one-dimensional separation in the original input. In the closed case a
tied start precedes its own end, so even a point becomes a proper ranked box.
The independent index sets are unchanged, as are their weights.

\subhead{Passing to weights.}
Take the independent family $U$ and discard its
zero-weight indices. Call the remaining set $V$. If $V$ is empty,
the frame as a single leaf suffices. Otherwise enclose its boxes strictly
in pairwise disjoint rectangular shells inside the frame. Perturb the shell
coordinates so that either choice of central horizontal or vertical segment
per shell gives an admissible family. Each representative spans its
shell. Distinct shells have distinct side and center coordinates on
each axis.

For a fixed choice of orientations we use the copy placement
of~\cite{KBSource} (\code{copy\_placement}, \code{weighted\_segments}).
Choose a common denominator $D>0$ so that $n_i=Dw_i$ is a positive
integer for each $i\in V$. Put $M=\max_{i\in V}n_i$. Let $\Delta$
be the least positive difference between distinct numbers among
the endpoint coordinates of the representatives and the frame
coordinates. For $0\le r<n_i$, translate representative $i$ by
\[
                   (u_r,u_r),\qquad u_r=\frac{r\Delta}{M+1}.
\]
Every strict comparison between original coordinates is preserved
because $0\le u_r<\Delta$. Thus all copies stay strictly inside the
frame, and distinct originals retain a separating axis. Copies of
the same representative have distinct supporting lines and distinct
longitudinal endpoint coordinates. This gives general position on
both axes, as required by the formal copy construction.

Apply Theorem~\ref{segment} to the copies. If $T$ consists of the
indices with at least one retained copy, then
\[
 D\wt{T}\ \ge\ \#\{\text{retained copies}\}\ \ge\ (1-\rho)D\wt{V}.
\]
Select one retained copy per index in $T$. On each axis the selected
endpoint coordinates and the original ones have the same order,
including ties within a representative. Interpolate in order, fixing
the frame endpoints, to obtain increasing coordinate homeomorphisms
that restore these copies to their original representatives.
Applying the maps to the dissection preserves corner counts and
interior containment. The passage argument below uses these restored
representatives. The width remains $P$ regardless of the number of
copies.

\subhead{Choose the representatives.}
Group the positive weights by $2^t\le w_i<2^{t+1}$, $t\in\mathbb Z$.
In one class, consider windows of $\ell$ consecutive shells met along a
horizontal or vertical line. A window is bad if fewer than a quarter of
the representatives are perpendicular to the line. KB's two-direction averaging lemma~\cite{KBLean} chooses orientations simultaneously so that the union $A$
of all bad windows satisfies $\wt{A}\le\rho\wt{V}$. It uses
\[
 8\le\ell\le2048(\lfloor\log_2 j\rfloor+1),
 \qquad 8\ell^2e^{-\ell/8}\le\rho.
\]
Each axis has at most $2h\ell$ windows in a class of $h$ shells.
Indeed, on sweeping a line, a single insertion or deletion changes
only the consecutive windows at that position. At most $\ell$ new
windows appear per event. Choose the orientations independently and
uniformly.
The bad-window probability is at most $e^{-\ell/8}$. Accounting for the
$\ell$ shells per window and the factor of two between weights in one
class gives the displayed tail bound. Now apply the weighted form of Theorem~\ref{segment}
to these orientations. For the exceptional set $E=(V\setminus T)\cup A$
we have $\wt{E}\le 2\rho\wt{V}$.

\subhead{Protect the heavy crossings.}
Put $b=(P+3)^2+1$ and $q=100b\ell j$. We spell out the invariant
for KB's local disk cuts~\cite{KB,KBSource}. Write $F$ for the frame,
$Q_i$ for shell $i$, and
\[
        \operatorname{fresh}(R)=\{i\in V:Q_i\subseteq\operatorname{int}R\}.
\]
The local theorem supplies a cap $c_0$ with $8\le c_0\le W$.
For a recursive call on a disk $R\subseteq F$ and family $X$ require
\[
 \operatorname{sides}(R)\le c_0,\qquad
 \operatorname{fresh}(R)\subseteq X
           \subseteq\{i\in V:Q_i\subseteq R\}.
\]
The frame and $V$ satisfy these conditions. If $|X|\le1$ we close
the disk directly, since each ranked box lies strictly inside its shell.

Otherwise the theorem groups the crossed shells $H\subseteq
\operatorname{fresh}(R)$ into at most $3b$ disjoint runs. A straight
passage through a run spans the shells it meets and hits at most one
isolated representative. A corridor split can be taken without
crossings. Protect the $q$ heaviest members of $H$, or all of $H$
if $|H|<q$, and call the protected set $D'$. Detours allow the
partition to retain every box in $X\setminus(H\setminus D')$ in a
child interior.

Let $\mu$ be the largest unprotected weight in $H$, or zero if none remains.
Within a run, every class of size at least $4\ell$ has at least
one eighth of its members in $E$ by KB's passage lemma.
To see the count, split the consecutive members of the class into
full windows and a remainder of size less than $\ell$. A bad window
lies in $E$. In a good one at least a quarter of the representatives
meet the passage, and at most one such representative over the
entire run can have survived the segment dissection. For a class of
size $h\ge4\ell$ this gives at least $(h-\ell)/4-1\ge h/8$
exceptions. The class weight is
at most $16$ times the exceptional weight in that class. Each shorter
class has fewer than $4\ell$ members. Summing its unprotected weight
over dyadic scales up to $\mu$ gives at most $16\ell\mu$ per run.
Since $q\mu\le\wt H$, disjointness gives
\[
 \wt{H\setminus D'}\le 16\wt{H\cap E}+48b\ell\mu
 \le 16\wt{H\cap E}+\frac{\wt H}{2j}.
\]

\subhead{Charging each shell once.}
Each child $K$ receives a subfamily of $X$. A terminal child may
isolate at most one ranked box strictly in its interior without
containing its entire shell. Every child on which we recurse contains
the shells of its assigned family and has at most $c_0$ sides.
Each shell in $H$ has a point outside all child interiors. Hence a
shell fresh in $K$ was fresh in $R$ and lies outside $H$. Its box
survives and lies strictly inside $K$. Disjoint child interiors force
its assigned child to be $K$. This proves the fresh-shell inclusion for
each recursive child. At each recursive call the family shrinks
or, at equal size, the side count drops. Thus
$(c_0+1)|X|+\operatorname{sides}(R)$ decreases strictly.

Use the potential
\[
 \Phi(R)=16\wt{E\cap\operatorname{fresh}(R)}
              +\frac{\wt{\operatorname{fresh}(R)}}{2j}.
\]
The fresh sets of the children are disjoint subsets of
$\operatorname{fresh}(R)\setminus H$. The bound on
$\wt{H\setminus D'}$ therefore pays for the loss at this split from
$\Phi(R)-\sum_K\Phi(K)$. Summing over the tree, the isolated index
set $Z\subseteq V$ satisfies
\[
 \wt V-\wt Z\le\Phi(F)=16\wt E+\frac{\wt V}{2j}
 \le \left(\frac{32}{64j}+\frac1{2j}\right)\wt V=\frac{\wt V}{j}.
\]

\subhead{Check the boundary budget.}
Since $L\ge\max\{300000,j\}$, we have $\ell\le L^2$, $b\le L^{35}$
and $1+100\ell j\le L^4$. Each split and each leaf therefore fit
\[
 300000(b+q)^2\le L(L^{35}L^4)^2=L^{79}\le L^{130}=W.
\]
The resulting disk tree isolates whole ranked boxes in distinct leaf interiors.
Since $1/j\le1/k=\delta$, this tree also gives the guarantee at tolerance $\delta$.
\end{proof}

\section{The algorithm and binary running time}\label{algorithm}
\begin{proof}[Proof of Theorem~\ref{target}]
We use the dynamic program of Kisfaludi-Bak~\cite[Section~2]{KB},
together with his ranked description enumerator and binary compiler
from~\cite{KBLean}. Lemma~\ref{grid} changes the width used by the
algorithm. We explain why a single finite program can compute the
new bound with the required cost.

\subhead{From a comparison tree to an answer.}
For a region $Q$ inside the frame, let $X(Q)$ contain all indices whose
closed ranked boxes lie strictly inside $Q$. Kisfaludi-Bak's finite description
enumerator is exact for pairs $(X(Q),\mathrm{sides}(Q))$ with $X(Q)\ne\varnothing$ and
side count at most $W$. A state retains the least side count for its set.
The set $X(Q)$ is computed on the \emph{whole} input. Rectangles
outside the independent comparison family remain eligible for the
algorithm. The enumerator can use general regions even though the
comparison tree consists of disks.

The dynamic program considers singletons and unions of child answers.
The children are nonempty proper subsets of the current state, pairwise
disjoint and with no conflict edge between them. Their costs must sum to
at most $W$. These tests imply feasibility, by induction on state size.
The tabulation fills states by increasing cardinality and resolves weight
ties deterministically using the sorted index lists.

Fix an independent $U$ and the comparison tree of Lemma~\ref{grid}.
Induct on the tree to show that the table value of a node's state
is at least the weight isolated below it. For this comparison give
an empty state value zero. When a subtree isolates no box, its comparison
weight is zero and nonnegativity suffices. At a leaf isolating a box the singleton choice
suffices. At a split discard children with empty states. If none
remain the comparison weight is zero and no transition is needed.
If one child has the parent state, disjointness forces every other
child state to be empty. The induction hypothesis for that child
gives the claim with the very same table value. Otherwise the remaining
states are proper subsets, compatible because the child interiors
are disjoint. Their minimum side counts fit the budget and the union
of their answers is a feasible transition. This proves the claim.
For empty input the program returns the empty family.

The actual table uses weights scaled by a positive common denominator.
The grid guarantee holds for \emph{every} nonnegative rational weight vector,
so it applies after scaling. Divide the comparison by the common factor
and use $1/k\le\eps$ and nonnegativity to obtain
\[
  \wt S\ \ge\ (1-1/k)\wt U\ \ge\ (1-\eps)\wt U .
\]

\subhead{Compute only the relevant width.}
The selector is KB's deterministic choice of an index set at a given width. If $n<W$, it checks all subsets for independence and returns a
best one. If $n\ge W$, it enumerates descriptions and runs the table.
In particular the selector never constructs the copies of weighted
segments or the geometric witnesses used above.
Consequently the machine needs only $\min\{n+1,W\}$. Write $M=n+1$ and
$[z]_M=\min\{M,z\}$. The rational header recovers $k$ exactly. Starting with
$k'=[k]_M$, compute
\[
 x_0=[2^{\,k'+2}]_M,\qquad x_1=[x_0^{1057}]_M,\qquad
 x_2=[x_1^{8712}]_M,\qquad x_3=[x_2^{130}]_M .
\]
Positive powers commute with clipping the base before a final clip. If
$k\ge M$, both width calculations already saturate because
$2^{M+2}\ge M$ and $W\ge M$. Hence $x_3=[W]_M$ in every case. Multiplying with a cap at each step avoids constructing the full width
when $W>n+1$. If the caller supplies $\eps$ directly, the program instead
starts with $k'=[\ceil{1/\eps}]_M$. The remaining operations are identical.

\subhead{Compile the table.}
Let $J$ include the accuracy header in the binary size measure.
Apply \code{capped\_table\_time\_of\_ranked\_proper} and
\code{stack\_compile} from~\cite{KBSource}. For some fixed
$e\in\mathbb N$ the uniform tree program has evaluation cost at
most $\sigma F^e$, where
\[
 (\sigma,F)=\begin{cases}
 (2^n,J+2)&n<W,\\
 (1,n^W(J+2))&n\ge W .
 \end{cases}
\]
Compiling to a binary stack program preserves the output.
The compiler overhead fits the same bound with $d=e+6$ in place of $e$.

\subhead{Encoding and execution.}
For a reduced rational $u/v$ with $v>0$, let $b(u/v)$ count the sign
and the binary magnitudes of $|u|$ and $v$, with at least one bit each.
Then $N=1+n+\sum_i\mathrm{rowBits}(B_i,w_i)$, where a row sums $b$ over
its four coordinates and weight. Set $J=N+b(\delta)$ and $n_*=\bb$.
The input is a binary prefix tree containing unary $n$, the flag, $\delta$
and the rows. The prefix encoding uses at most $8J$ bits
(\code{size\_input} in~\cite{KBSource}), including the tree structure.
The real $\eps$ specifies the guarantee externally.

The compiler produces a finite program on four binary stacks, charging each
push, pop and test, including the last loop test. It starts and finishes
with all auxiliary stacks empty. The decoder reads one complete prefix
tree and checks for duplicate and out-of-range indices. For a fixed $d>0$
the machine theorem gives the execution bound
\[
 t\ \le\ \begin{cases}2^n(J+2)^d & n<W,\\
 n^{dW}(J+2)^d & n\ge W.\end{cases}
\]
On the small branch $2^n\le n_*^{dW}$. Using $J+2\le n_*^{k+4}(N+2)$,
$k+4\le W$ and $k+2\le3k$ gives, for $A=3\,591\,347\,760$,
\[
 W\le2^{Ak},\qquad d(W+k+4)\le 2^d\,2^{Ak+1}\le 2^{(A+d+1)k}.
\]
Thus $C=A+d+1$ works for every accuracy and every input length.

For direct rational input $\eps$, take $J=N+b(\eps)$, compute the
capped $\lceil1/\eps\rceil$ as above and keep the factor $(J+2)^d$.
The same bound on $W$ applies. This proves both statements.
\end{proof}

\section{Scope of the formal proof}\label{formal}
The Lean 4.35.0 companion for this version is available on GitHub in
\href{https://github.com/aniket-basu-roy/misr-contraction-lean}{\code{misr-contraction-lean}}
at \href{https://github.com/aniket-basu-roy/misr-contraction-lean/commit/7408db32199718187b59d81992ee86bc7461087c}{commit~\code{7408db32199718187b59d81992ee86bc7461087c}}.
Palomar registration is pending.

We extend Kisfaludi-Bak's \emph{RectangleIndependentSet}~\cite{KBLean,KBSource},
reusing its panel geometry, sweeps, disk recursion, ranked dynamic
program and binary machine. The weighted independent set definitions
come from Bonnet and collaborators~\cite{BonnetLean}. We prove the
synchronized walk and transfer bounds, assemble the strips after
contraction and apply the upstream theorems with the smaller parameters.

\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.368\linewidth}>{\raggedright\arraybackslash}p{.595\linewidth}@{}}
\toprule
Argument & Where to find it in the companion\\
\midrule
Common and native cuts & \code{RealRound}, \code{ImprovedInstallation} and the walk proofs in \code{own}\\
Full return relation and transfer tests & \code{ExtraTrEnds}, \code{ExtraTrClock} and \code{Classified}\\
Physical pins and restrictions & \code{ResChart}, \code{ResFull}, \code{ResOpen} and \code{ResInherited}\\
Clips, centers and complete tilings & \code{RenderShort}, \code{PartialRank}, \code{SewLayer}, \code{SewSharp} and \code{FuseFinish}\\
All rounds and installation & \code{IterateDone}, \code{FuseUpdate} and \code{SegmentComplete}\\
Sweep and combination of scales & \code{ShadowSize}, \code{GlobalFrame}, \code{GlobalCounts} and \code{SharedScales}\\
Theorem~\ref{segment} and real accuracy & \code{Global.quantitative} in \code{ExplicitWidth} and \code{MISR.Statement.segment\_dissection}\\
Lemma~\ref{grid} and width computation & \code{WeightedLift} and \code{WeightedMachine}\\
Theorem~\ref{target} & \code{MISR.Statement.weighted\_misr} in \code{WeightedComplete}, with the direct rational-header variant in \code{WeightedRational}\\
\bottomrule
\end{tabular}
\end{center}

The public weighted theorem quantifies over a single program before
the accuracy and instance are supplied. It asserts both a run and
a successful execution with the stated time bound as fuel, as well as
successful decoding, independence and comparison with every independent
set. The theorem does not assume a panel refinement, a dissection or
an installation oracle. In particular, \code{Global.deferred} constructs
the installation used in the segment proof. The formal statement is
about the binary stack model of~\cite{KBLean}. The geometric witnesses
are existential. The abstract sharpness result of
Theorem~\ref{selector} has a separate proof in
Section~\ref{sec:words}. The abstract lower bound lies outside the scope of the
weighted Lean companion. Whether the exponent
of $n$ can be made polynomial in $1/\eps$ remains open.

\subhead{Attribution and use of AI.}
We build on S\'andor Kisfaludi-Bak's PTAS~\cite{KB}.
His provenance statement credits ChatGPT Astra 6.3 for the mathematical
ideas and results of that work. The Lax record~\cite{KBLean} credits
GPT-6.3 Astra and GPT-6.2 Sol as formalizers. We use 922 modules from
Kisfaludi-Bak's repository~\cite{KBSource} at revision
\code{5efe4579}, ported from Lean 4.33.0 to 4.35.0 with the adaptations
recorded in the companion.

For the present work, the author directed the investigation of the
accuracy dependence and requested adversarial checks. OpenAI ChatGPT
and Codex contributed extensively to the mathematical arguments,
proof audits, Lean proofs, integration, testing and exposition.

\begingroup
\small
\setlength{\bibsep}{4pt}

\endgroup
\end{document}